\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=28mm]{geometry}
\usepackage{microtype,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Sharp Resource Bounds for Single- and Multi-Action Spectral-Mass Certification},pdfauthor={Atsuo Sadahiro},pdfsubject={Spectral-mass certification; version 1.0.0},pdfkeywords={spectral certification, polynomial observations, composite hypotheses, resource bounds}}
\usepackage{enumitem}
\setlist{nosep}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\EE}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\Ber}{\operatorname{Ber}}
\newcommand{\acos}{\operatorname{arccos}}
\newcommand{\acosh}{\operatorname{arcosh}}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\norm}[1]{\left\|#1\right\|}
\title{Sharp Resource Bounds for Single- and Multi-Action Spectral-Mass Certification}
\author{Atsuo Sadahiro\\\normalsize Independent Researcher\\\normalsize ORCID: \href{https://orcid.org/0009-0007-0245-0426}{0009-0007-0245-0426}}
\date{13 December 2026 \quad Version 1.0.0}
\begin{document}
\maketitle
\begin{abstract}
We study discrimination of unknown probability measures carrying a specified mass in a low-energy window from measures supported outside a spectral gap. Observations are fresh binary outcomes with conditional means given by bounded polynomial expectations, and a polynomial of declared degree $m$ has cost $m^\alpha$. For fixed testing error, known degree-independent visibility, and the specified per-shot degree price, we derive sharp resource orders for single-action strategies, including arbitrary pre-data randomization, and for unrestricted multi-action strategies. In the near-pure regime, the two orders differ: multiscale rare-event measurements exploit small outcome variance, whereas a common simplex nuisance prior limits every randomized single-action strategy. We also give an exact finite-degree identifiability threshold, its equality case, and a fixed-error expected-budget extension. Secondary results quantify degree caps and degree-dependent attenuation. The conclusions concern the specified independent scalar observation model, not coherent quantum query complexity or hardware costs.
\end{abstract}

\section{Model and main results}\label{sec:model}
Fix $r\in(0,1)$, $0\le a<r$, $\delta=r-a$, and $w=1-\tau\in(0,1]$. Consider the two sets of probability measures on $[-1,1]$
\begin{equation}\label{eq:classes}
 \A=\{\mu:\mu([-a,a])\ge w\},\qquad
 \B=\{\nu:\operatorname{supp}\nu\subset[-1,-r]\cup[r,1]\}.
\end{equation}
The unknown law is fixed throughout a test. An action is a real polynomial $p$ of declared degree $m\ge1$, with $\deg p\le m$ and $\norm{p}_{\infty,[-1,1]}\le1$. It costs $m^\alpha$ ($\alpha\ge0$ fixed) and returns a sign $Y$ with
\begin{equation}\label{eq:oracle}
 \PP_\mu(Y=\pm1\mid p)=\frac{1\pm\ell_m\int p\,d\mu}{2}.
\end{equation}
Given the fixed unknown law, the past history and the current action, the next outcome has the conditional distribution in \eqref{eq:oracle}, generated using fresh independent randomness. For a pre-data fixed action sequence, the conditional joint law is a product; for adaptive choices, we do not condition on future actions. Visibility $\ell_m\in(0,1]$ is known. Unless specified otherwise it is independent of degree, denoted $\ell\ge\ell_0>0$, and may depend on resolution. Classical computational cost is excluded. A pathwise budget bounds the sum of action costs on every execution; both worst-case errors must be at most a fixed $e\in(0,1/2)$.

A randomized single-action strategy selects one polynomial and declared degree using a seed independent of the unknown law, before observing data. It may stop or decide based on observations but cannot switch actions. Let $B_{\rm single}$ be the infimal pathwise budget of this class, $B_{\rm fixed}$ that of deterministic single-action strategies, and $B_{\rm multi}$ that of unrestricted adaptive strategies. All asymptotic statements are for fixed $r,e,\alpha$ and fixed positive lower bounds on $w$ and (when applicable) $\ell$. The constants do not depend on $\delta,\tau,\ell$ within the indicated regimes; they need not be uniform as $r$ approaches an endpoint or $e$ approaches $0$ or $1/2$.

The scalar formulation includes observable spectral laws of finite self-adjoint operators with norm at most one. In particular a symmetric law with magnitude atoms $x_j\ge0$ and weights $w_j$ has a chiral realization by direct sums of blocks $\left(\begin{smallmatrix}0&x_j\\x_j&0\end{smallmatrix}\right)$ and an observation vector of norm one with components $\sqrt{w_j}$ in one chirality. No prescribed state-space dimension is imposed. We certify observable spectral mass, not the existence of invisible modes.

\paragraph{Finite-law reduction.} At any fixed declared degree cap $M$, the full hypothesis classes have exactly the same moment images as their finitely supported subfamilies. Indeed, for any compact support $K\subset[-1,1]$, the vector of the first $M$ moments belongs to the compact convex hull of $(x,\ldots,x^M)$ for $x\in K$. Carath\'eodory's theorem gives a representation by at most $M+1$ atoms of $K$. For $\B$ apply this directly to its closed gap support. For $\A$, write $\mu=w\mu_{\rm low}+(1-w)\mu_{\rm rest}$, where $\mu_{\rm low}$ is the normalized restriction to $[-a,a]$ and the residual is a probability law (omit it when $w=1$). This decomposition exists because the low mass is at least $w$. Compress both parts on their respective compact supports. The resulting measure preserves all moments through degree $M$ and still has low mass at least $w$. The support bounds are $2(M+1)$ for $\A$ and $M+1$ for $\B$ (and $M+1$ for $\A$ when $w=1$); these are not asserted to be sharp. The same causal conditional law at every history gives identical transcripts for any capped protocol under the original and compressed measures.

There is also an exact worst-case risk equivalence without a common degree cap, at any finite pathwise budget. Finite laws are weakly dense in each hypothesis: approximate on the gap support for $\B$, and separately on the two compact supports of the preceding decomposition for $\A$, preserving membership even at the closed-window boundary. Fix an admissible protocol and condition on its entire internal random tape, independent of the unknown law. Since each cost is at least one, a finite pathwise budget leaves a finite binary-history tree for that tape. Each terminal event probability is a finite sum of products of conditional probabilities from \eqref{eq:oracle}, hence is weakly continuous in the law. Dominated convergence over the tape preserves convergence of terminal probabilities. The supremum of each error therefore equals its supremum over the finite laws, even when different tapes use arbitrarily large degrees. Infimal finite pathwise budgets coincide for the full and finite-law classes. The fixed-error expected-budget orders transfer by the truncation comparison in Section~\ref{sec:expected}, applied to each class separately; no continuity at an unbounded stopping time is required. Every finite law is realized by a diagonal self-adjoint contraction and a unit observation vector with squared components equal to its atom weights. The reduction does not imply a bound at a prescribed Hilbert-space dimension.

\begin{theorem}[Exact finite-degree threshold]\label{thm:threshold}
Let $M\ge1$, $k=\floor{M/2}$, $s=(1+r^2-2a^2)/(1-r^2)$, and let $T_k$ denote the Chebyshev polynomial of the first kind. Set
\begin{equation}\label{eq:W}
 W_k=\frac{2}{1+T_k(s)}.
\end{equation}
The hypotheses have disjoint moment images through degree $M$ if and only if $w>W_k$. If $k\ge1$, the squared-energy laws attaining low mass $W_k$ while matching those moments are unique as an ordered pair. For fixed $a,r,M$ with $k\ge1$, as $u=w-W_k\downarrow0$ the optimal testing budget at degree cap $M$ is $\Theta(u^{-2})$ for degree-independent visibility bounded below. These assertions do not imply uniqueness of the signed laws or their operator realizations.
\end{theorem}

\begin{theorem}[Sharp single-action and multi-action budgets]\label{thm:main}
With degree-independent $\ell\ge\ell_0>0$ and $w\ge w_{\min}>0$, for $0\le\alpha\le2$ all three budget classes have order $\Theta(\delta^{-\alpha})$. For $\alpha>2$, let $t=\delta+\tau$ and $\lambda=1-\ell^2$. Uniformly as $\delta\downarrow0$,
\begin{equation}\label{eq:singlemain}
 B_{\rm fixed},\ B_{\rm single}=\Theta\bigl(\delta^{-\alpha}t^{\alpha-2}\bigr).
\end{equation}
In the joint near-pure regime $t=\delta+\tau\to0$ (no prescribed relation between $\tau$ and $\delta$),
\begin{equation}\label{eq:multimain}
 B_{\rm multi}=\Theta\!\left(\max\{\delta^{-2},\,\delta^{-\alpha}t^{\alpha-2}(t+\lambda)\}\right).
\end{equation}
The multi-action upper bound uses a nonadaptive finite menu with $O(1+\log(t/\delta))$ actions and an explicit cost allocation; the decision rule may use a convex least-favorable-pair calculation. At fixed $0<w<1$, all three budgets are $\Theta(\delta^{-\alpha})$ for every fixed $\alpha\ge0$. At $w=1$, they have order $\Theta(\delta^{-\min(\alpha,2)})$.
\end{theorem}

\begin{corollary}[Resource separation]\label{cor:ratio}
For $\alpha>2$ in the near-pure regime,
\begin{equation}\label{eq:ratio}
 \frac{B_{\rm single}}{B_{\rm multi}}=\Theta\!\left(\min\left\{(t/\delta)^{\alpha-2},\frac{1}{t+\lambda}\right\}\right).
\end{equation}
At ideal visibility its maximum asymptotic order over the near-pure mixture scales (not a finite-parameter optimal constant) is $\delta^{-g_*}$, where $g_*=(\alpha-2)/(\alpha-1)$, attained at $t\asymp\delta^{g_*}$. For degree-independent visibility the corresponding order is $\min(\delta^{-g_*},1/\lambda)$, with $1/0=\infty$. In the power regime $\tau\asymp\delta^\gamma$, $0<\gamma<1$, $\lambda\asymp\delta^\zeta$ (ideal visibility interpreted as $\zeta=\infty$), the budget exponent difference is $\min\{(\alpha-2)(1-\gamma),\gamma,\zeta\}$.
\end{corollary}

Theorem~\ref{thm:threshold} is proved in Section~\ref{sec:threshold}. The common-pair adaptive lower bound and the multiscale upper bound are in Sections~\ref{sec:angular}--\ref{sec:multi}; the randomized-single lower bound uses a different, common-prior argument in Section~\ref{sec:single}. Section~\ref{sec:expected} transfers the fixed-error orders to uniform expected budgets. Appendix~\ref{app:secondary} gives secondary degree-cap and attenuation results. A separation between strategy classes here is not a claim about finite optimal constants or about measurements returning more than two outcomes.

\section{Testing tools and cost bookkeeping}\label{sec:testing}
For probability vectors $P,Q$, write affinity $A(P,Q)=\sum_z\sqrt{P(z)Q(z)}$ and loss $H(P,Q)=1-A(P,Q)$ (one half the squared Euclidean distance between root-probability vectors). We use joint convexity of $H$, its contraction under common Markov kernels, and $\TV^2\le2H$, $H\le\TV$. These follow from Cauchy--Schwarz and concavity of the geometric mean.

\begin{lemma}[Budget lower bound and finite-menu upper bound]\label{lem:test}
Suppose one admissible pair has $H_i/c_i\le J$ for every permitted action, with prices $c_i\ge1$. Any adaptive protocol meeting both error bounds satisfies $B\ge C_e/J$, where $C_e=1-2\sqrt{e(1-e)}$. For a finite menu of actions let $\mathcal P$ and $\mathcal Q$ be the sets of \emph{joint vectors of action marginals} $(P_i)_i$ and $(Q_i)_i$ produced by a single admissible law in the respective hypothesis. Assume these vector sets are compact and convex; convexity of the individual coordinate images alone is insufficient. Suppose a cost allocation $\pi_i\ge0$, $\sum_i\pi_i=1$, satisfies
\begin{equation}\label{eq:alloc}
 \inf_{P,Q}\sum_i\pi_i H(P_i,Q_i)/c_i\ge R_0>0.
\end{equation}
A nonadaptive test attains both error bounds with budget at most $2\log(1/e)/R_0+\sum_i c_i$.
\end{lemma}
\begin{proof}
For the lower bound, induction on $\floor b$, the integer part of remaining budget, gives transcript affinity at least $\max(0,1-bJ)$. When $bJ<1$ and the chosen next action costs $c$, summing over outcomes yields the product lower bound $(1-cJ)(1-(b-c)J)\ge1-bJ$. Common conditional randomization averages this inequality, and stopping is a common kernel. Terminal decision affinity is at most $2\sqrt{e(1-e)}$, proving the bound. This proof works for infinite action sets with the stated uniform pair bound; it is not legitimate to change the hard pair from one action to another.

For the upper bound, smooth each marginal by independently replacing its outcome by a uniform draw with probability $0<\sigma\le R_0^2/32$. Each root-probability vector moves by at most $\sqrt{2\sigma}$, so the per-cost weighted affinity changes by at most $2\sqrt{2\sigma}\le R_0/2$. All smoothed probabilities are positive. Use $n_i=\ceil{2\pi_i\log(1/e)/(c_i R_0)}$ observations per action. Maximize $\sum_i n_i A(P_i,Q_i)$ over the two smoothed compact convex images. At a maximizing pair $(P^*,Q^*)$, directional derivatives in the two arguments imply
\[
 \begin{aligned}
 \sum_i n_i\EE_{P_i}\sqrt{Q_i^*/P_i^*}&\le \sum_i n_i A(P_i^*,Q_i^*),\\
 \sum_i n_i\EE_{Q_i}\sqrt{P_i^*/Q_i^*}&\le \sum_i n_i A(P_i^*,Q_i^*).
\end{aligned}
\]
Both inequalities have the same direction: for example, the derivative along the segment from $P^*$ to $P$ is half the first left side minus half the right side and is nonpositive. The other derivative is identical with the roles exchanged. Let $D$ be the product of the factors $\sqrt{P_i^*/Q_i^*}$ over all smoothed shots, and decide for the first hypothesis if $D\ge1$. Write $a_i=\EE_{P_i}\sqrt{Q_i^*/P_i^*}$ and $b_i=\EE_{Q_i}\sqrt{P_i^*/Q_i^*}$. By independence and Markov's inequality the first-hypothesis error is at most $\prod_i a_i^{n_i}$ and the second is at most $\prod_i b_i^{n_i}$; the latter includes ties. Since $\log x\le x-1$, each is bounded by
\[
 \exp\left(-\sum_i n_i H(P_i^*,Q_i^*)\right)\le e.
\]
The final inequality uses the smoothed weighted loss at least $R_0/2$ and the definition of $n_i$. Finally $\sum_i c_i n_i\le 2\log(1/e)/R_0+\sum_i c_i$. The convex-testing mechanism is classical; see \cite[Sections 2.3--2.4]{gjn}. For a finite menu, joint convexity and compact minimax also identify the best allocation value as $\min_{P,Q}\max_i H_i/c_i$.
\end{proof}

In the binary-mean convention $u,v\in[-1,1]$, the affinity loss is $1-\cos((\arcsin u-\arcsin v)/2)$. Thus
\begin{equation}\label{eq:hell}
 (u-v)^2/8\le H\le |u-v|/2,\qquad
 H\le \frac{(u-v)^2}{8(1-\ell^2)}\quad (|u|,|v|\le\ell<1).
\end{equation}
In the success-probability convention $u,v\in[0,1]$ we also use $(u-v)^2\le4(u+v)H$, obtained by bounding the squared difference of their roots. The strong trigonometric Bernstein--Szeg\H{o} inequality $|q'|\le m\sqrt{1-q^2}$ for real trigonometric polynomials of degree $m$ and norm at most one implies that $\arcsin q$ is $m$-Lipschitz (shrink $q$ and take the limit at the endpoints); see \cite{totik}. The ordinary Bernstein derivative inequality iterates to $\norm{q^{(j)}}_\infty\le m^j\norm q_\infty$. In particular, put
\begin{equation}\label{eq:angle}
 \theta_r=\acos r,\quad d=\acos a-\theta_r,\qquad
 \delta\le d\le\delta/\sqrt{1-r^2}.
\end{equation}
For the symmetric point laws $\mu_x=(\delta_x+\delta_{-x})/2$ at $a,r$, the loss of any degree-$m$ action is at most $\min(1,m^2d^2/8)$. Indeed the symmetrized polynomial composed with cosine is a bounded trigonometric polynomial; applying visibility is common bit-flip noise. These estimates and standard Hoeffding concentration will be used below.

\section{Exact finite-degree identifiability}\label{sec:threshold}
\begin{proof}[Proof of Theorem~\ref{thm:threshold}]
Write $y=x^2$, $b=r^2$, $z=a^2$, and
\begin{equation}\label{eq:chebfilter}
 q(y)=\frac{1+T_k((1+b-2y)/(1-b))}{2}.
\end{equation}
This is nonnegative on $[0,1]$, at most one on $[b,1]$, and at least $q(z)$ on $[0,z]$. Moment agreement implies $\EE_A q=\EE_B q\le1$, hence low mass at most $W=1/q(z)$.

For $k\ge1$ take $y_i=(1+b-(1-b)\cos(i\pi/k))/2$, $0\le i\le k$. Let $l_i$ be their Lagrange cardinal polynomials. At $z<b$, $l_i(z)$ has sign $(-1)^i$, $\sum_i l_i(z)=1$, and $\sum_i|l_i(z)|=T_k(s)$ by interpolation of the extremal Chebyshev polynomial. Consequently
\begin{equation}\label{eq:extremizers}
 A_y=W\delta_z+W\sum_{i\ \mathrm{odd}} |l_i(z)|\delta_{y_i},\qquad
 B_y=W\sum_{i\ \mathrm{even}} l_i(z)\delta_{y_i}
\end{equation}
are probability laws agreeing on powers through $k$. Their symmetric lifts agree on all energy moments through $2k+1$. For $k=0$, symmetric point laws suffice and $W=1$. This proves nonidentifiability at and below $W$. At equality for $k\ge1$, the nonnegative integral inequalities force the low atom at $z$ (strict monotonicity of $T_k$ outside $[-1,1]$), the remaining $A$ mass on odd extremal nodes, and all $B$ mass on even nodes. Testing with each $l_i$ fixes the weights, proving the squared-law uniqueness.

For $w>W$, $p=2q(x^2)/q(0)-1$ is normalized and separates the ideal mean intervals by at least $S=2(w/W-1)/q(0)$. Repeated sampling and the midpoint rule give both errors at most $e$ using $\ceil{8\log(1/e)/(\ell S)^2}$ observations. For criticality, mix the equality-case $A$ with its low point law in fraction $\vartheta=u/(1-W)$, $u=w-W$. For any action of degree at most $M$, write $P^*$ for the common outcome law of the equality pair and $Z$ for the outcome law of the low point. Since $P^*\ge WZ$ componentwise,
\begin{align*}
 H((1-\vartheta)P^*+\vartheta Z,P^*)
 &\le\frac{\vartheta^2}{2}\sum_{P^*>0}\frac{(Z-P^*)^2}{P^*}\\
 &\le\frac{u^2}{2W(1-W)}.
\end{align*}
The first inequality follows by rationalizing the square-root differences; the second uses $\sum Z^2/P^*\le1/W$. The pair is the same for every capped action. Lemma~\ref{lem:test} yields the inverse-square lower bound, and the explicit separator gives the upper bound. Here $k\ge1$ ensures $0<W<1$.
\end{proof}

The minimum degree for noiseless identifiability is
\begin{equation}\label{eq:minm}
 M_{\min}=2\left(\floor{\frac{\acosh(2/w-1)}{\acosh(s)}}+1\right).
\end{equation}
Strictness at equality explains the floor plus one. For example, at $r=1/2$, $a=3/8$, the thresholds for degree four and six are $W_2=576/961$ and $W_3=6912/19855$. Thus $w=1/2$ requires degree six. For fixed mixed $w\in(0,1)$, $M_{\min}=\Theta(\delta^{-1/2})$. This exact threshold is a spectral application of classical Chebyshev extrapolation. The extremal nodes and absolute Lagrange weights are closely related to the optimal polynomial prediction designs of Hoel and Levine \cite{hoel}, as described explicitly by Bos, Levenberg and Ortega-Cerd\`a \cite[Lemma 3.1 and Eq.~(14)]{bos}. The signed splitting in \eqref{eq:extremizers} addresses the present matching problem; we do not claim priority for the underlying extrapolation construction.

\section{Common angular witnesses and a high-degree filter}\label{sec:angular}
\begin{lemma}[Angular moment cancellation]\label{lem:angular}
Let $\tau>0$, $k\ge1$, $L=4k^2/\tau$, $s_1=k+1$, and suppose $Ld\le\theta_r$. There exist symmetric finite laws in $\A,\B$ with at most $\tau$ mass off the respective main magnitudes $a,r$. Their angular coordinates agree on powers through $k$. For each normalized degree-$m$ polynomial their ideal mean difference $\Delta$ satisfies
\begin{align}
 |\Delta|&\le2\min\{1,L^{s_1}(md)^{s_1}/s_1!\},\label{eq:angcap}\\
 |\Delta|&\le C_{s_1}\tau(md/\tau)^{s_1},\qquad
 |\Delta|\le md+4\tau .\label{eq:angref}
\end{align}
The same pair works simultaneously for all $m$.
\end{lemma}
\begin{proof}
Take low coordinate $-1$ and gap coordinates $u_i=L(1-\cos(i\pi/k))/2$, $0\le i\le k$. The interpolation construction in \eqref{eq:extremizers}, now on $[0,L]$ with extrapolation point $-1$, gives matched angular laws. Their low mass is
\[
 W=2/(1+T_k(1+2/L))\ge2/(2+\tau)>1-\tau,
\]
since $k\acosh(1+2/L)\le\sqrt\tau$ and $\cosh v\le1+v^2$ for $0\le v\le1$. The gap-law weight at $0$ is $Wl_0(-1)\ge W$ (every factor of $l_0(-1)$ exceeds one). Map coordinates to symmetric magnitudes $\cos(\theta_r-du)$. All gap coordinates remain in $[r,1]$, and $-1$ maps to $a$. The symmetrized polynomial in this coordinate has derivative bounds $(md)^j$. Taylor expansion at zero through order $k$ cancels by moment matching, with remainder at $u$ at most $(md|u|)^{s_1}/s_1!$. Since $L\ge1$, the two probability laws give the explicit factorial bound \eqref{eq:angcap}. More precisely the residual at $-1$ contributes at most $(md)^{s_1}/s_1!$, the residual at zero vanishes, and the two tails contribute at most $2\tau(mdL)^{s_1}/s_1!$. Thus
\[
 |\Delta|\le (md)^{s_1}(1+2\tau L^{s_1})/s_1!.
\]
At fixed $k=s_1-1$, substituting $L=4k^2/\tau$ gives $C_{s_1}\tau(md/\tau)^{s_1}$. This proves the first part of \eqref{eq:angref}. The constant $C_{s_1}$ need not be uniform in $s_1$; when the cap grows we use \eqref{eq:angcap} instead. Comparing main point means, with tails costing at most $2\tau$ on each side, gives the second part.
\end{proof}

For upper bounds, a high-degree filter can be formed by convolving the indicator of the angular low band with the normalized Fej\'er kernel
\[
 F_n(\theta)=\frac{\sin^2(n\theta/2)}{n\sin^2(\theta/2)}.
\]
The indicator has boundaries halfway between $\acos a$ and $\theta_r$, with reflection and $\pi$-periodicity. The convolution (using measure $d\theta/(2\pi)$) is an even polynomial in $x=\cos\theta$, in $[0,1]$, of degree at most $n-1$. Indeed $F_n\ge0$ and has integral $2\pi$; its normalized tail outside angular distance $d/2$ is at most $C/(nd)$ by $|\sin(\theta/2)|\ge|\theta|/\pi$ on $[-\pi,\pi]$. The filter is at least $1-C/(nd)$ on the low region and at most $C/(nd)$ on the gap. Taking $n=\ceil{C'/\delta}$ with a sufficiently large $C'$ depending on $w_{\min}$ gives constant ideal mean separation after mapping to $[-1,1]$. A fixed number of shots suffices at $\ell\ge\ell_0$. This proves the $O(\delta^{-\alpha})$ upper bound in every regime. The symmetric point pair and Lemma~\ref{lem:test} give the matching lower for $\alpha\le2$: the loss per cost is at most $C\delta^\alpha$. At $w=1$, the fixed action $x^2$ additionally has separation $r^2-a^2\asymp\delta$. For fixed $0<w<1$, $\alpha>2$, choose a fixed $s_1>\alpha$ in Lemma~\ref{lem:angular}; $L$ is then fixed and \eqref{eq:angcap} with \eqref{eq:hell} gives a uniform loss per cost $O(\delta^\alpha)$ for the same pair, proving the fixed-mixture lower.

\section{Integrated kernels and the adaptive lower bound}\label{sec:integrated}
\begin{lemma}[Monotone polynomial kernel]\label{lem:kernel}
For $b=r^2$, $z=a^2$, put $\theta(y)=\acos(2y-1)$, $\theta_b=\theta(b)$, and define
\begin{equation}\label{eq:kernel}
 K_n(y)=\tfrac12\{F_n(\theta(y)-\theta_b)+F_n(\theta(y)+\theta_b)\},\quad
 f_n(y)=\tfrac12\int_y^b K_n(v)\,dv.
\end{equation}
Then $K_n$ is a nonnegative polynomial of degree at most $n-1$, $f_n$ is nonincreasing of degree at most $n$, $|f_n|\le1$, and $f_n(b)=0$. Its positive boundary slope magnitude $L_n=K_n(b)/2$ satisfies $n/4\le L_n\le n/2$. If $a\ge r/2$ and $n\delta\le\sqrt{1-r^2}/4$, then $f_n(z)\ge b_r n\delta$, where $b_r=r/16$.
\end{lemma}
\begin{proof}
The even sum cancels the sine terms in the Fourier expansion, leaving a polynomial in $2y-1$. The Fej\'er bounds give $0\le K_n\le n$, and changing to angle coordinates gives $\int_0^1 K_n\le\pi/2$ (use evenness and $|dy/d\theta|\le1/2$). Hence $|f_n|\le\pi/4<1$. The value $F_n(0)=n$ gives the slope bound. On $[z,b]$, $|\theta'(y)|=1/\sqrt{y(1-y)}\le 2/(r\sqrt{1-r^2})$ because $a\ge r/2$. Since $b-z\le2r\delta$, $|\theta(y)-\theta_b|\le4\delta/\sqrt{1-r^2}\le1/n$. The elementary sine bounds give $F_n\ge n/4$ there and $K_n\ge n/8$. Integrating over $b-z\ge r\delta$ proves the last assertion.
\end{proof}

In the near-pure regime let $t=\delta+\tau\to0$. Choose $n=\ceil{(4/b_r)t/\delta}$. The kernel condition holds for sufficiently small $t$, and for every pair in the hypotheses,
\begin{equation}\label{eq:Dnsep}
 D_n:=\EE_A f_n(x^2)-\EE_B f_n(x^2)\ge(1-\tau)b_r n\delta-\tau\ge t.
\end{equation}
The action $f_n(x^2)$ therefore gives a deterministic single-action upper bound $O((t/\delta)^\alpha/t^2)$, by Hoeffding. For $t$ bounded below use the high-degree filter of Section~\ref{sec:angular}. Together these prove the single-action upper bound in \eqref{eq:singlemain} uniformly for $w\ge w_{\min}$.

For a multi-action lower bound at $\alpha>2$, the symmetric point pair gives $H/m^\alpha\le C\delta^2$. When $\tau\ge C_0\delta$, choose fixed integer $s_1>\alpha$ and $C_0$ large enough that the angular witness of Lemma~\ref{lem:angular} is admissible. Set $v=md/\tau$. From \eqref{eq:angref}, $|\Delta|\le C\tau v^{s_1}$ for $v\le1$ and $|\Delta|\le C\tau v$ for $v\ge1$. By \eqref{eq:hell}, the noisy affinity loss satisfies
\[
 H\le C\min\{|\Delta|,\Delta^2/\lambda\},
\]
with the second term omitted at $\lambda=0$. To see the uniformity in $m$, use $m^\alpha=(\tau/d)^\alpha v^\alpha$. Below $v=1$ the linear and squared bounds have factors $v^{s_1-\alpha}$ and $v^{2s_1-\alpha}$, respectively; above it they have factors $v^{1-\alpha}$ and $v^{2-\alpha}$. Each factor is at most one because $s_1>\alpha>2$. With $d\asymp\delta$, this yields simultaneously
\[
 H/m^\alpha\le C\delta^\alpha\tau^{1-\alpha},\qquad
 H/m^\alpha\le C\delta^\alpha\tau^{2-\alpha}/\lambda\quad(\lambda>0).
\]
This is a \emph{single common pair} for all choices of actions; Lemma~\ref{lem:test} applies even to adaptive queries. Since $t\asymp\tau$ in this case and $\max(\tau,\lambda)\asymp t+\lambda$, the lower bound in \eqref{eq:multimain} follows by combining with the point-pair lower bound. For $\tau<C_0\delta$, the right-hand side of \eqref{eq:multimain} is of order $\delta^{-2}$ and the point pair suffices.

\section{A variance-sensitive multiscale upper bound}\label{sec:multi}
\begin{lemma}[Rare-event polynomials]\label{lem:rare}
Let $n\ge2$ be dyadic and $\rho=\min(b,1-b)/2$. Define
\begin{equation}\label{eq:rare}
 h_n=f_n-\frac{L_n}{L_{n/2}}f_{n/2},\qquad
 C_\rho=1280/\rho^2,\qquad
 q_{n,\pm}=\tfrac12(f_n^2\pm h_n/C_\rho).
\end{equation}
Then $0\le q_{n,\pm}\le f_n^2\le1$ on $[0,1]$. Each action $p_{n,\pm}(x)=2q_{n,\pm}(x^2)-1$ is normalized with declared degree $4n$.
\end{lemma}
\begin{proof}
The boundary values $f_n(b)=f_{n/2}(b)=0$ and slopes $f_n'(b)=-L_n$, $f_{n/2}'(b)=-L_{n/2}$ give $h_n(b)=h_n'(b)=0$. Also $L_n/L_{n/2}\le4$. On $|y-b|\le\rho$ we have $y,1-y\ge\rho$, so $|\theta'(y)|\le1/\rho$. The kernel has trigonometric degree at most $n-1$ and norm at most $n$. Therefore $|f_n''|\le n^2/(2\rho)$ by the ordinary trigonometric Bernstein inequality, and adding the scaled bound for $n/2$ gives $|h_n''|\le n^2/\rho$.

On $|y-b|\le\rho/n$ the angle difference is at most $1/n$. The Fej\'er estimate implies $K_n\ge n/8$ there, and integration gives $|f_n(y)|\ge n|y-b|/16$. Taylor's theorem at the double zero gives
\[
 |h_n(y)|\le n^2(y-b)^2/(2\rho)\le128f_n(y)^2/\rho.
\]
Outside that interval monotonicity implies $|f_n(y)|\ge\rho/16$ while $|h_n(y)|\le1+4=5$. Hence $|h_n|\le1280 f_n^2/\rho^2$ on the outer interval as well. Since $\rho\le1$, the latter constant covers both intervals and the common zero. Consequently $0\le q_{n,\pm}\le f_n^2\le1$. The degree in $y$ is at most $2n$, hence at most $4n$ in $x$.
\end{proof}

\begin{proof}[Upper bound in \eqref{eq:multimain}]
Let $N$ be the smallest power of two at least $(4/b_r)t/\delta$. For small $t$, \eqref{eq:Dnsep} applies to $N$, so $D_N\ge t$. Include the base action $f_1(x^2)$ of cost $2^\alpha$ and the two rare-event actions at every dyadic $2\le n\le N$ of cost $(4n)^\alpha$. For a pair of laws write $D_n$ as in \eqref{eq:Dnsep}, $U=\max_{n\le N}|D_n|/L_n$ over these dyadic scales including one, and $V=NU\ge2t$. The signs of $f_n$ on the low and gap regions give
\begin{equation}\label{eq:second}
 \EE_A f_n^2+\EE_B f_n^2\le D_n+2\tau.
\end{equation}
Indeed $f_n^2\le f_n$ on the low region, $f_n^2-f_n\le2$ elsewhere, and $f_n^2\le-f_n$ on the gap region. Also $|D_n|\le V/2$. The sum of the two Bernoulli plus probabilities for either $q_{n,\pm}$ is at most $\lambda+|D_n|+2\tau$, since $1-\ell\le\lambda$. If $r_i=H_i/c_i$ denotes the affinity loss per cost for action $i$, the Bernoulli root inequality following \eqref{eq:hell} and $\ell\ge\ell_0$ give
\begin{align}\label{eq:telescopebound}
 \left|\frac{D_n}{L_n}-\frac{D_{n/2}}{L_{n/2}}\right|
 &\le C n^{\alpha/2-1}\sqrt{\lambda+\tau+V}
       (\sqrt{r_{n,+}}+\sqrt{r_{n,-}}),\\
 |D_1|/L_1&\le C\sqrt{r_0}.\notag
\end{align}
For either sign the observed probability difference is $\ell$ times the ideal $q_{n,\pm}$ difference. Its absolute value is at most $2\sqrt{(\lambda+\tau+V)\,H_{n,\pm}}$ up to a fixed numerical factor by \eqref{eq:second} and the Bernoulli root inequality. Subtract the two ideal differences, multiply by $C_\rho$, and divide by $L_n\ge n/4$. Because the prices are $(4n)^\alpha$, this gives the first line using $q_{n,+}-q_{n,-}=h_n/C_\rho$. The base action uses the squared-mean lower bound in \eqref{eq:hell}. All constants are uniform in the pair and in $\ell\ge\ell_0$; in particular no division by $\lambda$ is needed.

Set $a_n=n^{\alpha/2-1}$, $S=\sum_{2\le n\le N,\ n\ \mathrm{dyadic}}a_n$, and allocate cost fractions
\begin{equation}\label{eq:menu}
 \pi_0=1/2,\qquad \pi_{n,+}=\pi_{n,-}=a_n/(4S).
\end{equation}
For $R_w=\sum_i\pi_i r_i$, $r_0\le2R_w$. Cauchy--Schwarz bounds the sum over both signs and all scales by
\[
 \sum_{n,\pm}a_n\sqrt{r_{n,\pm}}
 \le \left(\sum_{n,\pm}a_n^2/\pi_{n,\pm}\right)^{1/2}\sqrt{R_w}
 =\sqrt8\,S\sqrt{R_w}.
\] Since $\alpha>2$, $S=O(N^{\alpha/2-1})$. Telescoping up to any scale and maximizing gives
\begin{equation}\label{eq:Vineq}
 V\le C N\sqrt{R_w}+C\sqrt{R_w N^\alpha(\lambda+\tau+V)}.
\end{equation}
At least one term is at least $V/2$, which gives either $R_w\ge c V^2/N^2$ or $R_w\ge cV^2/[N^\alpha(\lambda+\tau+V)]$. The function $v\mapsto v^2/(\lambda+\tau+v)$ is increasing on $v>0$. Since $V\ge2t$, $\tau\le t$, and $N\asymp t/\delta$, taking the smaller of these two lower bounds yields
\begin{equation}\label{eq:multiR}
 R_w\ge c\min\{\delta^2,\delta^\alpha t^{2-\alpha}/(\lambda+t)\}.
\end{equation}
The allocation \eqref{eq:menu} is fixed before data and works for every pair. The joint vectors of action marginals in Lemma~\ref{lem:test} are compact and convex: probability measures on the compact interval are weakly compact; both the closed low-mass condition and the closed gap support condition are weakly closed by Portmanteau's theorem; the constraints are affine inequalities, and the joint vector is a continuous affine image. All coordinates of each vector arise from the same law. Lemma~\ref{lem:test} gives the desired upper bound. The rounding cost is $O(N^\alpha)$ by geometric summation, absorbed by $N^\alpha(\lambda+t)/t^2$ since $(\lambda+t)/t^2\ge1/t$ for small $t$. Only the allocation is explicit; the terminal decision uses the convex least-favorable-pair rule of Lemma~\ref{lem:test}, not a claim of an explicit finite optimal constant. The matching lower bound was established in Section~\ref{sec:integrated}.
\end{proof}

\section{A common-prior lower bound for randomized single actions}\label{sec:single}
A lower bound based on a different pair for each action would not control a randomized selection. We instead construct a pair of priors, independent of the strategy seed, for which every single-action record has small total variation. The method of two fuzzy hypotheses is classical \cite[Theorem 2.15]{tsybakov}; see also \cite[Lemma 9]{jiao}. The following local estimates are the model-specific ingredients.

\begin{lemma}[Local range and root estimates]\label{lem:local}
Fix an integer $s\ge3$ and nodes $u_i=i/(s-1)$, $0\le i<s$. Suppose $F:\mathbb R\to[0,1]$ is $s$ times continuously differentiable with $\norm{F^{(s)}}_\infty\le z^s$, and let $R=\max_i F(u_i)-\min_i F(u_i)$. For a constant $C_s\ge1$ depending only on $s$,
\begin{equation}\label{eq:localder}
 \max_{j=1,2}\sup_{|u|\le1}|F^{(j)}(u)|\le C_s(R+z^s).
\end{equation}
If $|F'|,|F''|\le A$ on $[-1,1]$, then for $0\le h\le1/2$,
\begin{equation}\label{eq:localroot}
 H(\Ber(F(-h)),\Ber(F(0)))\le Ah^2.
\end{equation}
If instead $|F''|\le m^2$ globally, then $H(\Ber(F(\theta+d)),\Ber(F(\theta)))\le m^2d^2/2$ for all $\theta,d$.
\end{lemma}
\begin{proof}
Let $P$ be the Taylor polynomial at zero of degree $s-1$. For $j=0,1,2$ the error on $[-1,1]$ is at most $z^s/(s-j)!$. In particular $|P(u_i)-P(0)|\le R+z^s/s!$. Interpolate $P-P(0)$ at the fixed nodes and bound derivatives of the cardinal polynomials by their coefficient $\ell^1$ norms. This proves \eqref{eq:localder} and also $|F(-h)-F(0)|\le C_s h(R+z^s)$ for $0\le h\le1$.

For $A>0$, at $|u|\le1/2$ take the step $v=-F'(u)/(2A)$, so $|v|\le1/2$. Taylor and nonnegativity give $0\le F(u+v)\le F(u)-3F'(u)^2/(8A)$. Apply the same argument to $1-F$. Thus $F'^2\le(8A/3)\min(F,1-F)$. Regularizing the square roots by adding a positive constant and then taking the limit shows each of $\sqrt F,\sqrt{1-F}$ has Lipschitz constant at most $\sqrt{2A/3}$ on $[-1/2,1/2]$. Half the sum of squared root differences proves \eqref{eq:localroot}; $A=0$ is immediate. For the global variant take the unrestricted step $-F'/m^2$ to obtain $F'^2\le2m^2\min(F,1-F)$, giving the asserted constant (with the constant case immediate).
\end{proof}

\begin{lemma}[A translated simplex projection]\label{lem:simplex}
If $U$ is uniform on the $s$-vertex probability simplex, $s\ge3$, and $Z=\sum_iU_iv_i$ for real $v_i$ of range $R>0$, then for every shift $b_0$,
\begin{equation}\label{eq:translate}
 \TV(\mathcal L(Z),\mathcal L(Z+b_0))\le\min\{1,(s-1)|b_0|/R\}.
\end{equation}
\end{lemma}
\begin{proof}
Choose two coordinates at the minimum and maximum and condition on the others. If their sum is $S_0$, their conditional split is uniform, so $Z$ is uniform on an interval of length $S_0R$. The TV distance after translation is $\min(1,|b_0|/(S_0R))$. The hypothesis $R>0$ is essential: at $R=0$ the projection is a point mass and any nonzero translation is singular. In the subsequent proof the $R=0$ case is handled only by the root estimate. The density of $S_0$ is $(s-1)(s-2)S_0(1-S_0)^{s-3}$, hence $\EE(1/S_0)=s-1$. Mixture convexity proves the bound.
\end{proof}

\begin{proof}[Lower bound in \eqref{eq:singlemain}]
Fix $0<\eta<1-2e$, integer $s>\max(\alpha,2)$ and $K\ge\max(2,2(s-1)C_s/\eta)$. If $\tau\ge C_0\delta$, take $C_0$ sufficiently large that $L=Kd/\tau\le\theta_r/2$, and set $h=d/L=\tau/K\le1/2$. Define gap magnitudes $x_i=\cos(\theta_r-Lu_i)$, $0\le i<s$. Draw $U$ once, uniformly on the simplex, independently of the strategy seed. Define the following two priors on admissible spectral laws:
\begin{equation}\label{eq:prior}
 \nu_U=\sum_iU_i\mu_{x_i},\qquad
 A_U=(1-\tau)\mu_a+\tau\nu_U,\qquad B_U=(1-\tau)\mu_r+\tau\nu_U.
\end{equation}
Each law is held fixed during the test; the weights are not redrawn at each shot. All $x_i$ are in the gap region, and the supports have at most $s+1$ magnitudes. These priors do not depend on the seed distribution or the chosen polynomial.

Condition on the entire pre-data seed, including any randomness used in the action selection, and hence on its action $(p,m)$. It has the same law under both priors. Later randomization may be simulated by a common decision kernel. Its ideal plus probability on symmetric laws is the expectation of $q(x)=(1+(p(x)+p(-x))/2)/2$. Put $F(u)=q(\cos(\theta_r-Lu))$, $z=mL$. Repeated Bernstein bounds give $\norm{F^{(s)}}_\infty\le z^s$. Under the two priors the random ideal success probabilities are
\begin{equation}\label{eq:priorprob}
 P_A=(1-\tau)F(-h)+\tau\sum_iU_i F(u_i),\quad
 P_B=(1-\tau)F(0)+\tau\sum_iU_i F(u_i).
\end{equation}
Their difference is a deterministic shift. With pathwise budget $B$, at most $N_m=\floor{B/m^\alpha}$ shots can be taken. Generate the full ideal length-$N_m$ record conditional on the once-drawn law, then apply independent common bit flips to implement the actual visibility, simulate the stopping rule, and discard unused outcomes. This represents the seed-conditioned transcript and decision as a common Markov kernel of the ideal record, itself a common kernel of the scalar random success probability. A seed with $N_m=0$ yields no information. Use the range $R$ of Lemma~\ref{lem:local}.

\emph{Large local range.} If $z<1$ and $R\ge z^s$, the shift has magnitude at most $2C_s hR$. Lemma~\ref{lem:simplex}, scaled by $\tau$, bounds the TV of the success-probability laws by $2(s-1)C_s h/\tau\le\eta$. The same holds for the full transcript, independently of the number of shots.

\emph{Small local range.} If $z<1$ and $R<z^s$, including $R=0$, Lemma~\ref{lem:local} gives
\[ H(\Ber(F(-h)),\Ber(F(0)))\le2C_s h^2 z^s. \]
Joint convexity mixes both probabilities with the same nuisance term in \eqref{eq:priorprob}. Product affinity bounds the loss of $N_m$ independent observations conditional on $U$ by $N_m$ times the single loss. Mixing over $U$ and using $\TV^2\le2H$ yields
\begin{equation}\label{eq:lowtv}
 \TV(\mathrm{record}_A,\mathrm{record}_B)^2
 \le4C_s B d^2 L^{\alpha-2}z^{s-\alpha}.
\end{equation}
This bound covers vanishing Bernoulli variances and endpoints without dividing by the variance.

\emph{High degree.} If $z\ge1$, the global root bound of Lemma~\ref{lem:local} in the original angular coordinate gives $H\le m^2d^2/2$ for the two main points. The same mixing and product argument yields
\begin{equation}\label{eq:hightv}
 \TV(\mathrm{record}_A,\mathrm{record}_B)^2
 \le B d^2 L^{\alpha-2}z^{2-\alpha}.
\end{equation}
Since $s>\alpha>2$, both powers of $z$ in their respective regimes are at most one. For $B\le\eta^2/(4C_s d^2L^{\alpha-2})$, every seed therefore has TV at most $\eta$, also when $N_m=0$. The seed is identically distributed under both priors, so the seed-labelled transcript TV is at most $\eta$. The sum of errors averaged under the two priors is at least $1-\eta>2e$, contradicting the uniform error requirement. Substitution of $L=Kd/\tau$ gives the lower $\Omega(\delta^{-\alpha}\tau^{\alpha-2})$.

For $\tau<C_0\delta$, use the symmetric point pair at $a,r$, common to all actions, and Lemma~\ref{lem:test}; its $H/m^\alpha\le C\delta^2$ gives $\Omega(\delta^{-2})$. Combining the regimes proves \eqref{eq:singlemain} using the deterministic upper bound in Section~\ref{sec:integrated}. It also completes the proof of Theorem~\ref{thm:main}. The prior argument is restricted to a single action chosen before data: several projections of $U$ need not obey the one-dimensional translation bound. In particular, small total variation of each scalar marginal does not imply small total variation of their joint vector. An explicit illustration is given below; the adaptive multi-action lower bound instead uses the fixed pairs in Section~\ref{sec:integrated}.
\end{proof}

\begin{corollary}[Degree concentration for competitive strategies]\label{cor:degree}
Suppose $\alpha>2$, $\tau/\delta\to\infty$, and a randomized single-action strategy has budget at most $C\delta^{-\alpha}\tau^{\alpha-2}$ with $C$ fixed. For any $0<\eta<1-2e$, constants $c_1,c_2>0$ exist, independent of $\delta,\tau$, such that
\[
 \PP\{c_1\tau/\delta\le m\le c_2\tau/\delta\}
 \ge\frac{1-2e-\eta}{1-\eta}.
\]
\end{corollary}
\begin{proof}
Choose $K$ for this $\eta$ as in the common-prior proof. Then $Bd^2L^{\alpha-2}$ is bounded by a constant depending on $C,K,r$. For sufficiently small or sufficiently large $mL$, \eqref{eq:lowtv} or \eqref{eq:hightv} bounds TV by $\eta$; the large-range case already has that bound. Inside a fixed interval of $mL$ use TV at most one. A valid test needs TV at least $1-2e$ on the full seed-labelled transcript. Averaging gives the stated probability and $L\asymp\delta/\tau$ gives the degree scale. For $e=\eta=0.05$ the fraction is $17/19$. This is a probability-mass statement for a family with a fixed competitiveness constant $C$, not a bound on every seed. The degree interval may depend on $C,\eta,r,e,\alpha$ but not on the shrinking parameters.
\end{proof}

\paragraph{Why the scalar prior is not a multi-action lower bound.}
For a simple illustration, put $b=1/4$, $a=4999/10000$, $z=a^2$, $\tau=1/10$, and give the three nuisance squared-energy nodes $b,1/2,3/4$ uniform-simplex weights. Take the success polynomials $q_1(y)=y$ and $q_2(y)=(1+y+g(y))/3$ with $g(y)=(y-b)(y-1/2)(y-3/4)$. Both lie in $[0,1]$: $|g(y)|\le1$, and $1+y+g(y)$ lies between $0$ and $3$. For the priors with main atoms $z$ and $b$, respectively, their scalar projected means translate by $(1-\tau)(q_i(z)-q_i(b))$. The bound in \eqref{eq:translate}, after scaling by $\tau$, gives TV less than $1/200$ for either action (and for any length of its repeated record). But the joint ideal expectation vector has $P_2-(1+P_1)/3=(1-\tau)g(z)/3\ne0$ for the first prior and zero for the second. The two joint expectation laws are disjoint. This is not a finite-shot TV-one claim, nor a separation against all single polynomials: the contrast itself could be measured in this example. It only shows why the scalar projection estimate cannot be used jointly.

\begin{proof}[Proof of Corollary~\ref{cor:ratio}]
Divide \eqref{eq:singlemain} by \eqref{eq:multimain}; the algebra gives \eqref{eq:ratio}. At $\lambda=0$, the increasing term $(t/\delta)^{\alpha-2}$ and decreasing term $1/t$ balance at $t=\delta^{g_*}$. For general $\lambda$ the ratio is at most both $\delta^{-g_*}$ up to constants and $1/\lambda$; selecting the same balancing scale gives a matching order because $t+\lambda\asymp\max(t,\lambda)$. Substituting the two power laws gives the stated exponent difference. For instance, $\alpha=4$, $\ell=1$ and $\tau\asymp\delta^{2/3}$ give $B_{\rm single}=\Theta(\delta^{-8/3})$ and $B_{\rm multi}=\Theta(\delta^{-2})$. These are asymptotic comparisons, not finite guaranteed improvement factors.
\end{proof}

\section{Uniform expected-budget extension}\label{sec:expected}
\begin{theorem}[Truncation comparison]\label{thm:expected}
For a strategy class closed under stopping before an action and issuing a terminal decision, let $P_e$ be the infimum of valid pathwise budgets and $E_e$ the infimum of valid uniform worst-case expected costs (the supremum of the expected total cost over $\mathcal A\cup\mathcal B$), both with error at most $e$ on each hypothesis. Then for $0<\eta<1/2-e$,
\begin{equation}\label{eq:expected}
 \eta P_{e+\eta}\le E_e\le P_e.
\end{equation}
In particular the fixed-error budget orders above transfer to uniform expected budgets for deterministic single, randomized single, and adaptive multi-action classes, including degree caps. The comparison does not transfer finite constants at the original error tolerance or the degree-mass statement of Corollary~\ref{cor:degree}.
\end{theorem}
\begin{proof}
The right inequality is immediate. Given uniform expected cost at most $B$, couple the original test with one stopped just before an action would put the running cost above $B/\eta$, issuing a fixed decision on that event. Its pathwise cost is at most $B/\eta$. Under every admissible law, the two tests differ with probability at most $\PP(C>B/\eta)\le\eta$, where $C$ is the original total cost. Thus its two worst-case errors are at most $e+\eta$. Taking infima proves the left inequality, including nonattainment. Choosing a fixed $\eta$ gives the fixed-error asymptotic transfer because the rates were proved for every fixed error below one half. An expectation bound averaged only over a prior is not sufficient for this argument. The extension concerns fixed $e$ and uniform rates, not a joint limit of vanishing error, nor preservation of finite comparison constants.
\end{proof}

\section{Discussion and relation to prior work}\label{sec:discussion}
The comparison concerns fixed testing error as resolution and mixture scale vary. The hypothesis classes are composite and nonparametric; this matters when interpreting the separation. For a known pair of distributions, stationary control can already achieve the optimal fixed-sample-size binary Chernoff exponent \cite[Proposition 1]{nitinawarat}. That result uses a different hypothesis model and asymptotic regime. Sequential composite controlled sensing has also been studied, including exponential-family observations with a small-error expected-delay objective \cite{deshmukh}. We do not claim that the general use of multiple actions, convex testing, or mixture lower bounds is new. Our candidate contribution is the pair of sharp resource orders under the specified degree-price oracle, the common simplex prior controlling randomized single actions, and the matching explicit multiscale allocation.

Chebyshev moment matching with noisy moments can yield quantitative Wasserstein recovery \cite{musco}. The present two hypothesis classes have Wasserstein-1 distance at least $w\delta$ by testing the distance to the gap set, but recovering a distribution from moment observations and minimizing fixed-error binary polynomial acquisition cost are distinct tasks. The exact threshold in Theorem~\ref{thm:threshold} uses classical Chebyshev extrapolation \cite{hoel,bos}, in a different optimization setting from prediction variance. The associated polynomial and affinity tools are credited as prior mathematics. The priority of the model-specific sharp separation requires further review; this manuscript makes no exhaustive priority claim.

No coherent query, hardware measurement implementation, actual resource units, prescribed dimension, or simultaneous limit $e\to0$ is analyzed. The main theorem also does not cover an unknown visibility or general outcomes with several channels at once. The degree-cap and attenuation extensions below are separate from the degree-independent single/multi comparison. Earlier finite examples and matrix-valued moment analyses are not premises of these proofs.

\section*{Declarations}
\paragraph{Funding and competing interests.} The author declares no funding for this work and no competing interests.
\paragraph{AI assistance and verification.} This manuscript is primarily AI-generated, using ChatGPT for research development, mathematical derivations, drafting and revision, and Python for computational regression checks. The author has reviewed the manuscript, understands some parts of the proofs, and considers its claims and proofs reasonably correct to the best of the author's knowledge. Internal AI-assisted review and finite computational checks do not constitute independent peer review or formal verification. The author takes responsibility for the manuscript. No physical experiments are reported.
\paragraph{License.} This work is licensed under the \href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)} license.

\appendix
\section{Secondary degree-cap and attenuation frontiers}\label{app:secondary}
The results in this appendix concern multi-action budgets and are not needed for the common-prior proof of \eqref{eq:singlemain}. They are retained as supporting results rather than additional central claims.

\begin{theorem}[Intermediate degree caps]\label{thm:cap}
Fix $0<w<1$, degree-independent $\ell\ge\ell_0$, and $\alpha\ge0$. With a cap $M$ on declared degree, suppose $M^2\delta\to\infty$ and $M\delta\to0$. Let
\[
 S_M=\sup_{\deg p\le M,\ \norm p_\infty\le1}
 \inf_{\mu\in\A,\nu\in\B}\left(\int p\,d\mu-\int p\,d\nu\right).
\]
Then $S_M=\exp(-\Theta(1/(M\delta)))$ and the capped optimal budget satisfies
\begin{equation}\label{eq:caprate}
 \log B_{\rm multi}(M)=
 \begin{cases}
 \Theta(1/(M\delta)),&\alpha=0,\\
 \Theta(1/(M\delta)+\log(1/\delta)),&\alpha>0.
 \end{cases}
\end{equation}
At $M=\Theta(\delta^{-1/2})$ with a fixed positive relative slack above the exact threshold in \eqref{eq:minm}, $\log B_{\rm multi}(M)=\Theta(\delta^{-1/2})$. No claim is made for arbitrarily vanishing slack at that threshold.
\end{theorem}
\begin{proof}
For the lower bound take the common angular witness in Lemma~\ref{lem:angular} with
\[
 k=\floor{\min\left(\sqrt{\theta_r\tau/(4d)},\ \tau/(24Md)\right)}.
\]
Whenever $k\ge1$, it is admissible and $Lmd\le k/6$ for every $m\le M$. With $s_1=k+1$ and $s_1!\ge(s_1/\mathrm e)^{s_1}$, \eqref{eq:angcap} gives $|\Delta|\le2^{-k}$ and $H\le2^{-k-1}$. This bounds $S_M$ from above and, by Lemma~\ref{lem:test}, the budget from below. Here $\tau$ is fixed and positive. In the intermediate regime $M^2\delta\to\infty$ makes the second argument of the minimum asymptotically smaller than the first, and $M\delta\to0$ makes it diverge. Hence $k\asymp1/(M\delta)$; at the lower endpoint $k\asymp\delta^{-1/2}$. For $\alpha>0$ the uncapped lower bound supplies $\log B\ge c\log(1/\delta)$ as well.

For an upper bound use the kernel $f_n$ of Lemma~\ref{lem:kernel}, and set
\begin{equation}\label{eq:composed}
 t_n=1+f_n,\quad q(y)=\tfrac12(1+T_j(t_n(y))),\quad
 Q=\tfrac12(1+T_j(2)),\quad p(x)=2q(x^2)/Q-1.
\end{equation}
Here $t_n\in[0,2]$, $q\ge0$, $q\le1$ on the gap, and $q$ is nonincreasing on the low interval because $t_n\ge1$ there. Moreover $Q\le4^j$ and $p$ is normalized with degree at most $2jn$. The elementary Chebyshev bound $T_j(1+v)\ge1+j^2v$ for $v\ge0$ follows from convexity on $[1,\infty)$ and $T_j'(1)=j^2$. Choose $j=\ceil{16/(b_r w M\delta)}$, $n=\floor{M/(2j)}$. Under the intermediate hypotheses, $j=o(M)$, $n\ge M/(4j)$ eventually, and $n\delta\to0$. Thus $wq(z)-1\ge1$ and the ideal mean separation is at least $2\cdot4^{-j}$. A single-action midpoint test costs $O(M^\alpha 16^j)$, proving the upper orders and the lower bound for $S_M$. At the lower endpoint the strict relative degree slack ensures $w/W_k-1$ is bounded away from zero (use $\acosh(s)\asymp\sqrt\delta$ and the exact threshold). The normalized Chebyshev filter of Section~\ref{sec:threshold} then has separation at least $\exp(-C\delta^{-1/2})$, giving the endpoint upper bound.
\end{proof}

\begin{theorem}[Degree-dependent visibility]\label{thm:atten}
Assume $w\ge w_{\min}>0$, $0<\ell_m\le\bar\ell<1$ uniformly. The profile may vary with resolution but its comparison constants and $\bar\ell$ are fixed uniformly. The mixture $\tau$ may vary with resolution. If $\ell_m\asymp m^{-\kappa}$ for fixed $\kappa\ge0$, put $A_0=\alpha+2\kappa$. Then
\begin{equation}\label{eq:poweratten}
 B_{\rm multi}=\begin{cases}
 \Theta(\delta^{-A_0}),& A_0\le2,\\
 \Theta(\delta^{-A_0}(\delta+\tau)^{A_0-2}),& A_0>2.
 \end{cases}
\end{equation}
If instead $c_-\exp(-\lambda_+m^\kappa)\le\ell_m\le c_+\exp(-\lambda_-m^\kappa)$ for fixed positive $c_\pm,\lambda_\pm$ and $\kappa>0$, write $R=\max(1,\tau/\delta)$ and
\[
 \psi(\kappa)=\begin{cases}\kappa/(1+\kappa),&0<\kappa<1,\\\kappa/2,&\kappa\ge1.\end{cases}
\]
Then $\log B_{\rm multi}=\Theta(\log(1/\delta)+R^{\psi(\kappa)})$. If $R$ remains bounded, the sharper budget order is $\Theta(\delta^{-2})$.
\end{theorem}
\begin{proof}
By \eqref{eq:hell}, for a pair with ideal mean difference $\Delta$, its per-cost information is comparable to $\ell_m^2\Delta^2/m^\alpha$ with constants depending on $\bar\ell$. The single-action midpoint upper bound likewise uses effective price $m^\alpha/\ell_m^2$. Under power attenuation this is comparable to $m^{A_0}$. If $A_0\le2$, the point pair and high-degree filter of Section~\ref{sec:angular} give the two matching bounds. If $A_0>2$ and $\tau\ge C_0\delta$, the fixed common angular pair with $s_1>A_0$ in \eqref{eq:angref} has per-effective-price squared difference at most $C\delta^{A_0}\tau^{2-A_0}$ (use $v=md/\tau$, $v^{2s_1-A_0}\le1$ below one and $v^{2-A_0}\le1$ above one). If $\tau<C_0\delta$, the point pair gives the needed $O(\delta^2)$ bound. For the upper use the integrated kernel with $n=\ceil{(4/b_r)(1+\tau/\delta)}$ at small $t=\delta+\tau$, otherwise the high-degree filter. These arguments give \eqref{eq:poweratten} with uniform constants.

For exponential attenuation the point pair has per-cost information at most
\[ C\delta^2\sup_{m\ge1}m^{2-\alpha}\ell_m^2=O(\delta^2). \]
Suppose $R\to\infty$. For $\kappa<1$ split degrees at $M=\floor{R^{1/(1+\kappa)}}$. Use the same explicit minimum defining $k$ in the cap proof, now with variable $\tau$; its two arguments have orders $\sqrt R$ and $R/M$, since $d\asymp\delta$. As $\kappa/(1+\kappa)<1/2$, the latter determines $k\asymp R^{\kappa/(1+\kappa)}$ and exponentially small information for every $m\le M$. For $m>M$ the \emph{same} pair is suppressed by the visibility bound, giving per-cost information at most $C\exp(-cR^{\kappa/(1+\kappa)})$. For $\kappa\ge1$, instead use the exact matched energy pair from \eqref{eq:extremizers} through $M=\floor{c_0\sqrt R}$ with $c_0$ sufficiently small. For $M\sqrt\delta$ sufficiently small, $T_{\floor{M/2}}(s)\le1+C M^2\delta$. Since $M^2\delta\le c_0^2\tau$, its low mass is at least $1-\tau$. Above $M$, the same pair is exponentially attenuated with exponent $R^{\kappa/2}$. The adaptive lower bound follows from Lemma~\ref{lem:test} in both cases and the point pair supplies the logarithmic term.

For the upper when $\kappa<1$ use \eqref{eq:composed} with $M=\ceil{R^{1/(1+\kappa)}}$, $j=\ceil{A R/M}$, $n=\floor{M/(2j)}$ and fixed $A$ sufficiently large depending on $r,w_{\min}$. For large $R$, $j=o(M)$ because $\kappa<1$, so $n\ge M/(4j)$; also $n\delta\le M\delta/(2j)=O(\tau R^{-2\kappa/(1+\kappa)})\to0$ uniformly. In particular the kernel estimate applies. The product $j^2 n\delta\ge j M\delta/4$ has lower bound $A\tau/4$. The kernel and Chebyshev estimates give $wq(z)-1\ge\tau$, so the ideal separation is at least $2\tau4^{-j}$. Visibility, cost and Hoeffding give the log budget upper $O(\log(1/\delta)+R^{\kappa/(1+\kappa)})$; here $\tau\ge\delta$ for $R>1$. For $\kappa\ge1$ choose Chebyshev index $j=\ceil{C\sqrt R}$ in \eqref{eq:chebfilter}. The inequality $T_j(1+v)\ge1+j^2v$ gives $wq(z)-1\ge\tau$ for $C$ large, and $q(0)\le\exp(O(j))$. The degree is $2j$, so the same calculation gives the upper logarithmic order with exponent $\kappa/2$. For bounded $R$ the fixed bounded degree kernel has separation of order $\delta$ and visibility bounded below at those degrees, giving the sharper upper bound. All lower witnesses are independent of subsequent measurement choices.
\end{proof}

\end{document}